\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\degp}{d^+}
\newcommand{\detour}{\Delta}
\newcommand{\file}[1]{\texttt{#1}}
\title[Cycle descent through order thirteen]{Cycle-decreasing arc reversals\\
in tournaments through order thirteen}
\author{Nazeeh Abdul-Hadi}
\date{December 2026}
\hypersetup{pdfauthor={Nazeeh Abdul-Hadi},
pdftitle={Cycle-decreasing arc reversals in tournaments through order thirteen}}
\begin{document}
\raggedbottom
\begin{abstract}
Every nontransitive tournament on at most thirteen vertices admits
a single arc reversal decreasing the total number of simple directed
cycles, counted once up to rotation. We prove the new case by
a computer-assisted classification. At minimum semidegree four or
five, orient the tournament or its converse so the minimum is
attained as an outdegree. From any such vertex consider the arcs
whose endpoints have at least two common out-neighbors.
Exactly nine isomorphism types of marked tournaments of order
thirteen fail strict decrease. All nine have proper modules, and
choosing a head of maximum outdegree among the candidates always
works. At order fourteen a prime tournament remaining strong after
any three deletions already has a failing candidate.
\end{abstract}
\maketitle

\section{The statement and a choice of arc}

For a tournament $T$, let $C(T)$ be the number of simple directed
cycles, summed over lengths $3$ through $|T|$, up to cyclic
rotation. Write $T^e$ for the result of reversing just the arc $e$.
Call $e$ decreasing when
$\detour(e)=C(T^e)-C(T)<0$. The tournament case of \'Ad\'am's
problem \cite{Adam,Garden,Survey} asks for such an arc in every
nontransitive tournament. Thomassen's counterexamples to the
general problem \cite{Thomassen} omit adjacencies. The unrestricted
tournament question remains open.

\begin{theorem}\label{th:main}
Every nontransitive tournament of order at most thirteen contains
a decreasing arc.
\end{theorem}

A module is a vertex set seen uniformly by each outside vertex.
A tournament is prime if it has no proper module of size at
least two. For an arc $x\to y$ call $y$ \emph{eligible} at $x$
if $x,y$ have at least two common out-neighbors.
We use the following more precise result. Isomorphisms of marked
tournaments must send tail to tail and head to head.

\begin{theorem}\label{th:mark}
Let $d$ range over $4,5$, $T$ over all tournaments of order
thirteen with outdegrees in $[d,12-d]$, and $x$ over all
vertices of outdegree $d$ in $T$.
\begin{enumerate}
\item Across all these choices there are exactly nine types of
$(T,x\to y)$ with $y$ eligible and $\detour(x\to y)\ge0$.
Their underlying tournaments are pairwise nonisomorphic.
In all nine cases $d=\degp(y)=4$, there are exactly two common
out-neighbors and the change is strictly positive.
\item Each of the nine tournaments has a proper module of size
two or three. Thus in a prime tournament every eligible head
gives a decreasing reversal.
\item For every such $T,x$ there are eligible heads.
Every one maximizing outdegree among
the eligible heads gives a decreasing reversal.
\end{enumerate}
\end{theorem}

The marked result through order twelve had no exceptions in the
corresponding range \cite{Twelve}. At order thirteen, eight of
the new types have a triangle module and hence already admit
descent by the module argument \cite{Module}. The ninth has
only two nontrivial proper modules, each a pair. The marked
classification identifies a decreasing arc at the specified
tail even in this last case.

\begin{proof}[Proof of Theorem~\ref{th:main} assuming
Theorem~\ref{th:mark}]
Use the earlier result through order twelve \cite{Twelve,Eleven}.
A smallest counterexample is strongly connected. Indeed, the
strong components are totally ordered with all arcs forward
between them. Any cycle lies inside one component, and reversing
an arc within that component cannot create a cycle meeting
another component.

Let $d$ be the minimum of all indegrees and outdegrees. Taking
the converse if necessary, assume some $x$ has outdegree $d$.
Reversing all arcs preserves the counts by reversing the cyclic
orders, also after any corresponding single reversal.
Strong connectivity gives $d\ge1$. For $d\le3$ use the
minimum-neighborhood theorem \cite{Small}. For $d=4,5$ apply
Theorem~\ref{th:mark}. At $d=6$ the tournament is regular,
and the regular completion calculation \cite{Regular} gives
descent at every arc. We give its verification in
Section~\ref{s:regular}. No larger $d$ is possible.
\end{proof}

\section{The optimization with one neighborhood fixed}

Label the marked arc $12\to11$, writing $x=12$, $y=11$.
Let $H=T-\{x,y\}$ have vertex set $V=\{0,\ldots,10\}$.
Write $X,Y\subseteq V$ for the out-neighbors in $H$ of $x,y$,
respectively. In $H$ let $P_{ij}$ count simple directed paths
from $i$ to $j$, with $P_{ii}=1$ for the singleton.
Define
\[
 W_i=\sum_{j\notin X}P_{ij}+\sum_{j\in X}P_{ji},
 \qquad W(S)=\sum_{i\in S}W_i .
\]
The weights need only $H,X$. In particular $W_i\ge1$ since
exactly one sum includes the singleton at $i$.

\begin{lemma}\label{l:weights}
The signed change is
\[
 \detour(x\to y)=W(X\setminus Y)-W(Y\setminus X).
\]
\end{lemma}

\begin{proof}
Every gained cycle uses $y\to x$ and leaves a nonempty simple
path in $H$ from $X$ to $V\setminus Y$. Every lost cycle leaves
one from $Y$ to $V\setminus X$. This fixes the rotation and gives,
with sets in products denoting indicator columns,
\[
 X^{\mathsf T}P(\mathbf 1-Y)-Y^{\mathsf T}P(\mathbf 1-X)
 =(X-Y)^{\mathsf T}\bigl(P(\mathbf 1-X)+P^{\mathsf T}X\bigr).
\]
Singleton interiors give precisely the triangles.
\end{proof}

Put $U=12-d$ and $k_i=\degp_H(i)$.
The exact constraints for a marked tournament are
\begin{align}
 |X|=d-1,\quad d\le |Y|\le U,\quad |X\cap Y|\ge2,
                                                     \label{eq:pivots}\\
 d\le k_i+2-\mathbf 1_X(i)-\mathbf 1_Y(i)\le U
 \quad(i\in V).                                     \label{eq:old}
\end{align}
Hence $d-2\le k_i\le U$, and the following restrictions
describe \eqref{eq:old} completely.
\[
\begin{array}{c|l}
 k_i&\text{membership of }i\\ \hline
 d-2&\text{neither set}\\
 d-1&\text{at most one set}\\
 U-1&\text{at least one set}\\
 U&\text{both sets}\\
 \text{other allowed values}&\text{unrestricted}
\end{array}
\]

Fix an allowed $X$ and put $j=|X\setminus Y|$. Call the
members of $X\setminus Y$ shortcuts and those of $Y\setminus X$
returns, after the corresponding two-step paths. Then
\[
 0\le j\le d-3,\qquad |Y\setminus X|\ge j+1 .
\]
At $j=0$ the change is strictly negative.

\begin{lemma}\label{l:greedy}
For fixed $H,X$ and $j\ge1$, the following choices maximize
the change whenever a feasible $Y$ exists.
\begin{enumerate}
\item Include as shortcuts all vertices of degree $d-1$ inside
$X$. Exclude those of degree $U$. Fill to $j$ using the
largest remaining weights inside $X$.
\item Include as returns every vertex outside $X$ of degree
$U-1$. Exclude those of degree $d-2$. Fill to at least $j+1$
using the smallest eligible weights outside $X$, stopping as
soon as the lower bound holds.
\end{enumerate}
The chosen sets must exist and the resulting $|Y|$ must be
at most $U$.
\end{lemma}

\begin{proof}
The membership table gives the forced and forbidden entries.
The two optimizations involve disjoint sets. Each additional
optional return lowers the change strictly. The minimum return
count is the larger of $j+1$ and the forced count. If this would
exceed the upper constraint on $|Y|$, no larger count works.
For each fixed size, exchanging a smaller optional shortcut for
a larger one can only increase the objective, and the return
comparison is reversed. This proves the claim.
\end{proof}

For a quick strict test use the largest permitted shortcut
weight $a$ and the smallest permitted return weight $b$.
For $d=4$, only $j=1$ needs checking and $a<2b$ suffices.
For $d=5$, the values are $1,2$ and $2a<3b$ suffices for both.
Equalities survive these tests. The classifier retains one
maximizer of every group $(H,X,j)$ with nonnegative maximum.
A further pass tries every $Y$ in those groups, including any
other maximizers.

\section{Exhausting the bases}\label{s:bases}

\subsection*{Generating marks}
Every required $H$ has all outdegrees in $[2,8]$. For a
tournament $K$ of order ten or eleven, first minimize outdegree,
then among the minima minimize
\[
 \rho_K(v)=\sum_{v\to u}8^{\degp_K(u)} .
\]
Retain all tied vertices as possible marks. Only invariance
under isomorphism matters here.

Generate representatives of every type through order nine by
adjoining a vertex with each possible out-neighborhood.
To identify types choose a minimum outdegree root. Group
the remaining vertices by outdegree and relation to the root,
order the groups by those data and enumerate all orders within
each group. Record all pair orientations in that order with
the root first. Minimize the binary word over these choices
and all tied roots. Isomorphic inputs have the same minimum.
Equal words exhibit an isomorphism. Since deleting the last
vertex of any tournament gives a smaller tournament, the
procedure is exhaustive by induction.

For each of the $191536$ nine-vertex representatives, add
vertices $9,10$ in succession, trying every mask. Require
the added vertex to be a retained mark at each step. At order
ten require outdegrees in $[1,8]$. At eleven require outdegrees
in $[2,8]$ and minimum outdegree at most minimum indegree.
In case of strict inequality test both that orientation and
its converse. At equality generate both orientations directly.

\begin{lemma}\label{l:cover}
Every base required by \eqref{eq:old} appears up to isomorphism
in a tested orientation.
\end{lemma}

\begin{proof}
Choose the orientation of $H$ with minimum outdegree at most
minimum indegree, taking either in a tie. Its degrees still lie
in $[2,8]$. Delete a retained mark, leaving a tournament of
order ten with outdegrees in $[1,8]$. Delete a retained mark
again. The remaining nine vertices can be identified with a
generated representative. The two deleted vertices have
allowed masks in the reverse order, and the converse rule
covers the original orientation. At every step the minimum
outdegree is at most the floor of the mean outdegree.
\end{proof}

\subsection*{A labelled count}
Write $a$ for the number of automorphisms of the nine-vertex
parent, computed by extending degree-preserving bijections
one vertex at a time and checking every determined arc.
Let $t,u$ be the numbers of tied marks at ten and eleven.
The contribution of the encoding to the labelled count of
bases, multiplied by $2520\cdot27720$, is
\begin{equation}\label{eq:mass}
 \frac{11!}{a}\,\frac{2520}{t}\,\frac{27720}{u}\,e,
 \qquad e=\begin{cases}
 2&\text{in the strict case},\\
 1&\text{in the equality case}.
 \end{cases}
\end{equation}
Indeed, assigning the two deleted labels in order and identifying
the nine remaining vertices gives the factor $11!/a$ after
summing over masks. More explicitly, before division by $a$,
each labelled base with two specified admissible marks has
$a$ identifications with the parent. Summing first over the
ten-vertex marks with weight $1/t$, then over the eleven-vertex
marks with weight $1/u$, removes their multiplicities. Converse
pairs the strict class with the class not directly generated.
Every displayed division is exact.

Summing \eqref{eq:mass} and dividing out the scale gives
\[
 \frac{1\,982\,903\,387\,530\,761\,968\,025\,600}{69\,854\,400}
 =28\,386\,234\,618\,445\,824
\]
labelled bases. The independent check in \file{thirteen-audit.py}
starts with the empty score
multiset and counts all labelled tournaments by adjoining a
last vertex. From each class of $a_i$ labels of score $i$ choose
$b_i$ beaten by that vertex. Those $b_i$ keep score $i$, the
others gain one, and the new score is $\sum_i b_i$. Multiply
by $\prod_i\binom{a_i}{b_i}$ and sort the new list. At order $s$
the whole table sums to $2^{\binom{s}{2}}$. Keeping only final
outdegrees in $[2,8]$ gives the same count.

\section{Computing the path matrices}\label{s:paths}

For a set $S$ of allowed vertices let $P^S_{ij}$ have the
singleton convention above, and value zero if an endpoint is
absent. For $j\in S$ use
\[
 P^S_{ij}=\mathbf1_{i=j}+
     \sum_{\substack{v\in S\\v\to j}}P^{S\setminus\{j\}}_{iv}.
\]
This is a disjoint partition at the last step. Compute these
tables on a nine-vertex parent once.

For a tournament $K$ define $B_K(a,b,c,d)$ as the number of
ordered pairs of vertex-disjoint nonempty paths from $a$ to
$b$ and from $c$ to $d$. To obtain a path matrix after inserting
$z$, first keep the old paths. For old endpoints $i,j$ the
additional paths have count
\[
 \sum_{b\to z,\ z\to c} B_K(i,b,c,j).
\]
When $z$ starts or ends the path, retain only the other piece,
using the old path matrix. Include the singleton at $z$.

To construct $B_{K+z}$ itself, keep old pairs and add pairs
where $z$ is on the first path, then those where it is on
the second by exchanging the paths. For the first contribution
enumerate a second path $c\cdots d$ in $K$ and a disjoint
suffix $v\cdots b$ of the first path after $z$. On the
unused set $S$, the count of prefixes $a\cdots u$ leading
into $z$ is $P^S_{au}$. Require $u\to z\to v$ when both
pieces are present. Empty prefix or suffix is allowed by
omitting its incidence test and setting the corresponding
endpoint to $z$. Empty pieces each contribute one. All choices
with the same predecessor and successor can thus be tabulated
before choosing the mask at $z$. Splitting at $z$ is unique.
The computation in \file{thirteen.cpp} uses this construction
at $z=9$ and then obtains the final single-path matrix at
$z=10$.

\subsection*{Integer ranges}
For $r$ free internal labels put
$E_r=\sum_{\ell=0}^r r!/(r-\ell)!$.
A path with two prescribed distinct endpoints on ten vertices
has at most $(E_8+9)/2=54805$ possibilities. For two or more
internal letters at most one ordering of an internal list
and its reverse can work. With one singleton in a disjoint pair
there are at most $E_7=13700$ choices. With four distinct
endpoints there are at most $7E_6=13699$ choices by splitting
the ordered list of other letters. The partial sums in the
insertion tables count subsets of these possibilities, so
unsigned $16$-bit entries suffice. More explicitly, for a fixed
pair of predecessor and successor, any nonzero contribution is
realized by some orientation at the inserted label, with the
two endpoints distinct when both occur.

On eleven labels an endpoint count is at most $E_9=986410$,
so each $W_i$ is at most $10850510$. Even eleven weights
fit in a signed $32$-bit integer, as do all differences and
quick tests. The largest shift in computing $\rho$ is $24$,
with at most five summands. There are at most
$191536\cdot2^{19}$ raw insertion pairs. Each tests at most
two orientations, two values of $d$, $2^{11}$ choices of $X$
and two positive $j$ values. Thus ordinary totals fit in
$64$ bits. The scaled labelled totals and the accumulated
matrix check use unsigned $128$-bit integers.

\section{The nine exceptions}

\begin{proof}[Computer-assisted proof of Theorem~\ref{th:mark}]
In the out-neighborhood of $x$, the average internal outdegree
is $(d-1)/2$. Thus some head has at least two wins there, which
is precisely eligibility.

Apply Lemmas~\ref{l:greedy} and \ref{l:cover}, with all masks $X$
meeting the forced and forbidden membership tests. The numbers
in Table~\ref{tab:run} sum the $256$ rows of \file{thirteen.txt}.
An encoding includes the marks used during generation and can
occur in more than one test. The degree tests counted here are
for the two orientations when required, after the base degree
bounds and the condition that strictly fewer than $d-1$ labels
are forced into both sets. If the number forced is larger,
there is no $X$, and at equality there is no shortcut.

\begin{table}[ht]
\caption{Nonregular search and expansion of the reports.}
\label{tab:run}
\centering\small
\begin{tabular}{lr}
\hline
Nine-vertex representatives & $191\,536$\\
Ten-vertex encodings & $9\,755\,804$\\
Eleven-vertex encodings & $578\,380\,624$\\
Degree-four tests & $760\,548\,378$\\
Degree-five tests & $283\,425\,205$\\
Choices of $X$ reaching detailed optimization & $53\,414\,853$\\
Groups with nonnegative maximum & $8$\\
Feasible $Y$ in those groups & $554$\\
Nonnegative marked completions & $9$\\
\hline
\end{tabular}
\end{table}

For each of the eight outputs of \file{thirteen.cpp}, keep its
$H,X$ and $j$ and try \emph{all} $2^{11}$ masks $Y$.
Check both endpoints and every old degree directly. Compute $P$
anew by growing paths one vertex at a time with their used set
and last vertex as state. Evaluate the two path sums before
subtraction in Lemma~\ref{l:weights}. The reported maximum is
attained and agrees with the recomputation for every group.
The eight groups are recovered from the recorded graphs by
restricting to the first eleven labels, taking the converse
when minimum outdegree exceeds minimum indegree, and reading
the first nine labels. The program \file{thirteen-locate.cpp}
reruns every extension of each of these eight parents. The
multiset of reports agrees exactly, including the parent
residue counts. A separate check allows both neighborhoods
to vary on all eight bases. For each old label it tries all
four pairs of incidences subject to \eqref{eq:old}, retaining
only the final pairs of masks meeting \eqref{eq:pivots}. It
recomputes paths by choosing the first step on the still
available set. Across $31569$ feasible assignments it gives
the same nine failures.

\begin{table}[ht]
\caption{All failures, with $x=12$, $y=11$. The last column
gives the totals for each maximizing eligible head, in order.}
\label{tab:nine}
\centering\small
\begin{tabular}{crrrcl}
\hline
Type&$C(T)$&$C(T^{x\to y})$&$\detour$&Heads&New totals\\ \hline
0&391578&391915&337&0&307312\\
1&389029&389086&57&0&304351\\
2&405098&405335&237&0&318233\\
3&377470&377663&193&0&297265\\
4&392609&392715&106&8&290186\\
5&387134&387259&125&0, 1&301409, 279403\\
6&344064&344101&37&8&272535\\
7&364322&364331&9&1&284975\\
8&454975&455107&132&2&310338\\ \hline
\end{tabular}
\end{table}

The nine labelled graphs in \file{thirteen-audit.txt} have
the distinct original totals in Table~\ref{tab:nine}.
Thus even the unmarked tournaments are pairwise nonisomorphic.
For each, $x,y$ both have outdegree four and exactly two common
out-neighbors. In types $0$ through $7$ some three labels form
a triangle seen uniformly by every other label.
In type $8$ the only proper modules of size at least two are
$\{5,6\}$ and $\{9,10\}$. These facts follow by testing each
proper subset for uniform incidence and testing the internal
scores of the triples. The largest outdegree of an eligible
head is eight in every row. In particular the bad head never
maximizes. This proves all three assertions.
\end{proof}

\subsection*{Counting labelled exceptions}
For the fixed ordered pair $12\to11$ there are
$993\,381\,079\,962\,800\,559\,360$ labelled tournaments
satisfying the hypotheses of Theorem~\ref{th:mark} with the
marked head eligible, across the two possible $d$.
Precisely $146\,361\,600$ of these fail.
Here is a separate derivation in \file{thirteen-mass.py}.

For each fixed labelled score list on eleven vertices, recursively
remove one vertex. Choose which vertices beat it in the required
number and decrement their scores. Memoize the sorted smaller
list since a relabelling preserves the count. Invalid scores have
count zero and the empty list has count one. For
$r=|X\cap Y|$ and $k=|Y|$ the sizes of the four classes
(neither, shortcut, return, both) are
\[
 11-(d-1)-k+r,\qquad d-1-r,\qquad k-r,\qquad r .
\]
Multiply by their multinomial coefficient. For a fixed assignment
of classes distribute the score multiset to the labels in all
distinct ways meeting \eqref{eq:old}, summing the list counts.
This gives the stated total over $d,r,k$ without using the
generation marks. For each of the nine exceptional tournaments,
permutations preserving the marked endpoints and all arcs number
three in the first eight cases and one in the last. The count
is obtained by separating the endpoints, repeatedly grouping
vertices within each class by their numbers of wins into each
class, and testing every permutation within the resulting classes.
The number of distinct exceptional labellings is therefore
$8\cdot11!/3+11!$. These counts refer to one fixed ordered
pair of labels.

\subsection*{Recounting every reversal}
For the nine representatives we count all $9\binom{13}2=702$
reversals in \file{thirteen-all.cpp}. Start a cycle at its least
label $i$ and extend paths by unused labels larger than $i$.
Accumulate counts by used set and last vertex and add the count
to the total every time the last vertex beats $i$. This gives
one contribution per rotation class. Independently enumerate
all original simple paths by depth first search. For each
$u\to v$, if $Q(u,v)$ is the number of such paths between
the indicated endpoints, the direct cycle counts satisfy
\[
 C(T^{u\to v})+1+Q(v,u)=C(T)+Q(u,v).
\]
The one corrects for the direct arc. All counts here and in the
fourteen-vertex check fit in unsigned $64$ bits since even the
number of distinct-letter nonempty words is at most $e\,14!$.

\section{The regular case}\label{s:regular}

For clarity we recall the input from \cite{Regular} and a
second computation of its extrema. Orient the two deleted
labels as $x\to y$. In a regular tournament of order thirteen,
$|X|=5$, $|Y|=6$, and the old scores $k_i$ are $4,5,6$.
There are equally many, say $a$, of scores four and six.
The vector $m=X+Y$ satisfies $m_i=k_i-4$. Among the
$11-2a$ labels of score five, exactly $5-a$ must be shortcuts
and all others returns. Every choice works. In the difference
of the two path sums of Lemma~\ref{l:weights}, one can use
$Y$ in place of $X$ in the definition of $W$ since the
difference of the two weight vectors is a skew-symmetric
matrix applied to $X-Y$. Averaging the two formulas gives
\[
 2\detour=(X-Y)^{\mathsf T}\bigl(P(2\mathbf1-m)+P^{\mathsf T}m\bigr).
\]
Choose the $5-a$ largest coordinates of the vector in parentheses
among the score-five labels.

\begin{table}[ht]
\caption{Largest regular changes and direct recounts at equality.}
\label{tab:reg}
\centering\small
\begin{tabular}{crrrr}
\hline
$a$&Encodings&Maximum change&Before&After\\ \hline
0&67709&$-47109$&1232341&1185232\\
1&100243&$-39345$&1231518&1192173\\
2&1320837&$-36632$&1235106&1198474\\
3&5046870&$-36493$&1225531&1189038\\
4&4628696&$-37377$&1219362&1181985\\
5&825330&$-39671$&1246426&1206755\\ \hline
\end{tabular}
\end{table}

For $a=0,1$ delete any pair or the unique exceptional pair,
respectively, in arc order. The remaining nine scores are in
$[3,5]$, and every one must become five. This determines both
incidences at scores three and five and leaves either split at
score four. Retain exactly the choices giving the two added
vertices the required scores. For $a\ge2$ delete two low
vertices in arc order. Generate all nine-vertex parents with
scores in $[2,6]$. Attach the two deleted vertices with masks
of sizes three and four, retaining exactly the cases in which
all old vertices have final scores in $[4,6]$. For a low
vertex its rank is the ordered pair of its numbers of wins
against low and high vertices. Minimize the pair of ranks of
the deleted vertices lexicographically over low arcs and keep
every tie. This covers each base. In each parent generation
one can prune a partial graph if an existing score exceeds
the final upper bound or cannot reach the required lower
bound even after all further insertions.

The earlier program uses a weighted subset recursion in the two
directions. The new \file{thirteen-regular.cpp} computes the
full $P$ by Section~\ref{s:paths} on the same base enumeration
and recovers all six extrema in Table~\ref{tab:reg}. The
labelled count in each bin is checked against the prescribed-list
recursion by dividing by the number of allowed marks, namely
$55$ at $a=0$, one at $a=1$, and the number of tied minimum
pairs otherwise. The six extremizers are reconstructed and
recounted directly. The additional check in \file{thirteen-cross.py}
tries every shortcut set on each of the six printed bases and
recovers the maxima. Every reversal in the regular case therefore
removes at least $36493$ cycles, with equality possible.

\section{Limits and additional checks}

\begin{proposition}
At order fourteen, primeness and strong connectivity after
every three vertex deletions do not suffice to make every
eligible head at minimum semidegree four decreasing.
\end{proposition}

\begin{proof}
Use labels $0,\ldots,13$ with the following consecutive outgoing
masks, where bit $j$ indicates a win against $j$. The masks are
\[
\begin{gathered}
 1662,\ 10108,\ 12152,\ 16240,\ 5856,\ 7872,\ 6784,\\
 12559,\ 15985,\ 7296,\ 14528,\ 147,\ 2055,\ 6769 .
\end{gathered}
\]
This is a one-vertex extension of type $2$. Checking every
proper subset of at least two vertices finds an outside vertex
distinguishing two members. For each nonempty $S$ with $S\cup N^+(S)$ proper, count the
out-neighbors of $S$ outside it. The minimum is four. This is exactly
vertex connectivity, since deleting the external out-neighbors
leaves a cut with no arc leaving $S$, and every deletion
destroying strong connectivity leaves such a nonempty proper
side. The outdegrees lie in $[4,9]$.

The out-neighbors of $12$ are $0,1,2,11$. The eligible ones
are $0,11$ of respective outdegrees eight and four. By
\file{fourteen-mark.cpp} the total is $2086869$. Reversing
$12\to11$ increases it to $2094180$, while reversing
$12\to0$ lowers it to $1724347$. The complete table of the
$91$ individual reversals has $38$ decreases. The same two
independent counts as for order thirteen give these numbers.
\end{proof}

\subsection*{The two prime examples}
Take the labelled prime examples in \cite{Basins} and apply the
selection rule also to their converses. In each orientation there
are three minimum-outdegree tails. At order eighteen their degree
is three, outside Theorem~\ref{th:mark}. Each has one eligible
head. At order twenty-seven their degree is four and each has
two eligible heads. Table~\ref{tab:tests} gives the totals for
the maximizing heads. All eligible choices decrease on these
examples, despite the three increasing reversals inside the
distinguished triangle of each example.

\begin{table}[ht]
\caption{Totals for each maximizing eligible choice.}
\label{tab:tests}
\centering\small
\begin{tabular}{crrr}
\hline
Order&Before&After&After in converse\\ \hline
18&188912652&139033212&131096703\\
27&190993844628354&150731476313681&146851027174297\\ \hline
\end{tabular}
\end{table}

\subsection*{Reproduction and scope}
The ancillary files contain programs and complete reports.
Use \file{sh thirteen-replay.sh controls} in the ancillary
directory to repeat the short checks and
\file{sh thirteen-replay.sh full} for the entire enumeration.
The latter is the verification of the search, including the
absence of any further reports. There are $256$ groups of
parents, assigned by zero-based index modulo $256$, so the
computation can also be divided into ranges. A row of
\file{thirteen.txt} records its group, parent count, ten- and
eleven-vertex encoding counts, two degree test counts, count
reaching the detailed optimization, number of reports, sum of
the entries $P_{01}$ before any converse test and scaled
labelled count. Reports are compared as a multiset.

Additional controls compare individual table entries with
direct traversal on twelve bases and the optimization with
literal mask enumeration, including synthetic weights with
many nonnegative maxima. Lean verifies the marked formula,
weight positivity, the two quick tests, the averaging argument
and the exchange inequality. The exhaustive classifications
and the program implementations are external computations.

\end{document}